\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\hypersetup{pdftitle={Mean exceedance for Bernoulli sums with three equal exceptional weights},pdfauthor={Robert Barritz}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\file}[1]{\nolinkurl{#1}}
\PaperTitle{Mean exceedance for Bernoulli sums with three equal exceptional weights}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{31 October 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Let $n\ge1$ and let $a,b\ge0$ satisfy $3a+nb=1$.
For independent Bernoulli$(p)$ variables we give a proof that
$\Pp[a(B_0+B_1+B_2)+b\sum_{i=3}^{n+2}B_i\ge p]\ge p$
for $0\le p\le1/3$, with strict exceedance in the interior.
There is no ordering assumption on the two weight values.
The key step combines two complementary reflected pairs among four
conditional binomial tails. Their weights reduce the remaining estimate
to a middle-tail bound of one third, rather than one half.
A ceiling comparison and classical binomial bounds leave 103 exact
finite inequalities. Together with the earlier one- and two-exceptional
results, this covers two positive weight values when at least one
value class has multiplicity at most three.
\end{abstract}
\PaperAssuranceStatus{The theorem, corollary and new analytic arguments
are provisional candidate results. They have written proofs, adversarial
AI examination and exact checks of the finite premises; the infinite
range also depends on the analytic reductions and cited candidate results.
No qualified human mathematical examination or formal verification is
recorded. Complete mechanical checking or qualified human critical
examination of the load-bearing arguments is still missing before these
results can be treated as established.}

\section{Introduction and main result}

Milojevi\'c and Sudakov~\cite{ms} conjecture that independent
Bernoulli$(p)$ variables and nonnegative weights summing to one satisfy
\begin{equation}\label{eq:general}
 \Pp\!\left[\sum_i w_i B_i\ge p\right]\ge p,
 \qquad 0\le p\le\tfrac13.
\end{equation}
We treat three equal distinguished weights and an arbitrary number of
equal remaining weights. The latter will be called ordinary weights;
they need not be smaller than the distinguished weights.

\begin{theorem}\label{thm:main}
Let $n\ge1$ be an integer and $a,b\ge0$ satisfy $3a+nb=1$.
For independent Bernoulli$(p)$ variables $B_0,\ldots,B_{n+2}$,
\begin{equation}\label{eq:main}
 \Pp\!\left[a(B_0+B_1+B_2)+b\sum_{i=3}^{n+2} B_i\ge p\right]
 \ge p\qquad(0\le p\le\tfrac13).
\end{equation}
For $0<p<1/3$, the event in~\eqref{eq:main} may be replaced by strict
exceedance.
\end{theorem}

The last assertion is $\Pp[S>p]\ge p$, not $\Pp[S>p]>p$.
Relative to the earlier support-seven, one-exceptional and
two-exceptional candidate results~\cite{seven,one,two}, the added
shape territory has positive unequal values and $n\ge5$, hence support
at least eight and arbitrarily large finite support.
The following is a routine union of the three small-multiplicity results.

\begin{corollary}\label{cor:union}
Inequality~\eqref{eq:general} holds for every finite nonnegative
normalized weight vector whose positive entries take one value, or take
exactly two values at least one of which occurs at most three times.
This candidate consequence inherits the status of its component results.
\end{corollary}
\begin{proof}
Discard zero coordinates. If one positive entry remains, its weight
is one and for $p>0$ the non-strict event is that its bit succeeds,
with probability $p$; at $p=0$ the assertion is immediate.
For at least two equal positive weights, use the
equal-weight case of the one-exceptional theorem~\cite[Theorem~1]{one}.
For exactly two positive values, exchange their names if necessary.
A class of size one uses~\cite[Theorem~1]{one}; a class of size two
uses~\cite[Theorem~1]{two}; a class of size three uses
Theorem~\ref{thm:main}. Each gives the non-strict event on the closed
bias interval, including its endpoint.
\end{proof}

\paragraph{Context and attribution.}
First Proof System~A~\cite{firstproof} gives the non-strict inequality
for all weight vectors at $p=2/k$, integer $k\ge6$, and contains
pivot, losing-family and coalescence precursors to the capacity approach.
The reciprocal-bias non-strict coupling already appears in the 2010
conference version of Alon, Emek, Feldman and Tennenholtz~\cite{aeft},
in the remark after Lemma~4.3.
Complementing Proposition~4.5 of Fokkink, Meester and
Pelekis~\cite{fmp}, with theorem numbers referring throughout to the
published ALEA edition, supplies the strict inequality at reciprocal biases
$1/k$ for $k\ge4$; their Theorem~4.4 has a separated-threshold
hypothesis and does not fill this diagonal interval.
These precedents are not special cases claimed as new here.
Our contribution is the complete three-exceptional family and its
four-tail integration, using classical binomial reflection and
median/tail estimates~\cite{kaas,doerr}.
Perrin and Redside's \emph{Generalization of Simmons' theorem}~\cite{perrin}
could not be read in full; related primary citations suggest
ordinary-binomial overlap, but do not resolve that source or certify
priority. No unqualified first-result claim is made.

\paragraph{Strategy and the obstruction.}
The intended reader knows elementary probability, binomial laws and
finite product measures. A capacity minimization reduces arbitrary
real weights to endpoints with integer raw threshold $r$ and ratio $d$
of denominator at most three. At such an endpoint let
$t=r/(n+3d)$, $q=1-t$, $X\sim\Bin(n,t)$ and
$T_i=\Pp[X>\lfloor r-id\rfloor]$. Conditioning on the three
distinguished coordinates gives
\begin{equation}\label{eq:H}
 H=q^3T_0+3tq^2T_1+3t^2qT_2+t^3T_3.
\end{equation}
The two-exceptional argument's middle-tail premise $T_1\ge1/2$
fails here: for $n=5,d=4,r=5,t=5/17$,
\[
 T_1=\frac{652625}{1419857}<\frac12.
\]
Instead we prove both $T_0\ge1-T_3$ and $T_1\ge1-T_2$.
Their weighted combination makes $T_1\ge1/3$ sufficient.
A ceiling substitution reduces this middle-tail estimate to a fixed
binomial comparison. Classical estimates cover its infinite range,
leaving an explicitly complete list of 103 finite premises.

\section{Inherited inputs and the passage to capacity}

We use the published support-seven candidate~\cite[Corollary~2]{seven} for
normalized vectors of support at most seven, and the one-exceptional
candidate~\cite[Theorem~1 and Section~3]{one}. In particular the latter
gives the equal-binomial input
\begin{equation}\label{eq:equal}
 \Pp[\Bin(N,r/N)>r]\ge r/N,
 \qquad r\ge1,\quad N\ge3r+1,
\end{equation}
for integers $N,r$. Their candidate assurance is inherited.
The following bridge also derives the strict interior from an input
stated only with a non-strict event.

\begin{lemma}[Finite-support bridge]\label{lem:bridge}
For a fixed finite weight vector, suppose the non-strict
mean-exceedance inequality holds for every bias in an interval.
Then its strict-event form holds at each interior bias.
\end{lemma}
\begin{proof}
Fix an interior bias $p$. There are only finitely many subset sums.
For $u>p$ sufficiently close to $p$, the families
$\{S\ge u\}$ and $\{S>p\}$ coincide. The given inequality gives
$\Pp_u[S>p]\ge u$. The probability of this fixed family is a
polynomial in $u$; let $u\downarrow p$.
\end{proof}

\begin{lemma}[Increasing-event propagation]\label{lem:propagate}
Let $A$ be a fixed increasing event on finitely many bits, and write
$h(u)=\Pp_u(A)$. If $0<t\le u<1$ and $h(t)\ge t$, then
$h(u)\ge u$.
\end{lemma}
\begin{proof}
Variance tensorization and the pivotal-coordinate formula for $h'$
give $h(1-h)\le u(1-u)h'$. For a nonconstant event $0<h<1$ on
$(0,1)$, so $\log(h/(1-h))-\log(u/(1-u))$ is nondecreasing.
The assertion follows; constant events are immediate. This is the
classical product-measure reliability argument, included to expose
the reduction used here.
\end{proof}

For now take $n\ge5$, $a,b>0$ and an original bias
$0<\alpha<1/3$. If a coordinate is larger than $\alpha$, its
success already gives strict exceedance with probability $\alpha$.
Otherwise let $D$ be the downset of subsets of weight at most
$\alpha$. Every singleton belongs to $D$.
For $i=0,1,2,3$, let $r_i$ be the greatest number of ordinary
successes allowed in row $i$ of $D$, and put $r_i=-1$ for an empty
row. Then $1\le r_0\le n$ and $r_1\ge0$.

\begin{lemma}[Capacity endpoints]\label{lem:capacity}
To prove strict exceedance for these original weights, it suffices
to prove
\begin{equation}\label{eq:endpoint}
 \Pp[dY+X>r]\ge t,
 \qquad t=\frac r{n+3d}<\frac13,
\end{equation}
where $X\sim\Bin(n,t)$ and $Y\sim\Bin(3,t)$ are independent,
$1\le r\le n$ is integral, and either $d=0$ or $0<d\le r$
has reduced denominator at most three.
\end{lemma}
\begin{proof}
Minimize the maximum weight of a member of $D$ over all normalized
nonnegative coordinate vectors. This is a continuous convex objective
on a compact simplex. Averaging within the two permutation classes
gives an optimum with three equal weights $u$ and $n$ equal weights
$v$. For $\rho=u/v$ the objective is
\[
 t=\min_{\rho\ge0}\max_{i:\,r_i\ge0}
       \frac{i\rho+r_i}{n+3\rho}.
\]
The original vector is feasible, so $0<t\le\alpha<1/3$;
positivity holds since every singleton lies in $D$.
The face $v=0$, or $\rho=\infty$, has value at least $1/3$
because an exceptional singleton belongs to $D$.
At $\rho=0$ the objective is $r_0/n$, giving the equal case
of~\eqref{eq:endpoint} by~\eqref{eq:equal}.

At a positive minimizer, row zero must be active. Each row has derivative
\[
 \frac{d}{d\rho}\frac{i\rho+r_i}{n+3\rho}
   =\frac{in-3r_i}{(n+3\rho)^2}.
\]
For an active row $i>0$ the numerator satisfies
\[
 in-3r_i=(i-3t)(n+3\rho)>0.
\]
Thus its ratio has positive derivative. If row zero were inactive,
a small left move would decrease every active row while preserving
all inactive gaps, contradicting minimality. Row zero alone has
negative derivative, so some positive row is active too. Their
intersection gives
\[
 d=\rho=\frac{r_0-r_i}{i},\qquad i\in\{1,2,3\},\qquad r=r_0.
\]
Hence the denominator bound holds. Row one and $r_1\ge0$ give
$d+r_1\le r$, so $d\le r$.

The full threshold downset of this capacity vector contains $D$.
Its strict upper event is therefore contained in $D^c$; equality of
the two families is unnecessary. If~\eqref{eq:endpoint} holds, then
$\Pp_t(D^c)\ge t$. Lemma~\ref{lem:propagate} yields
$\Pp_\alpha(D^c)\ge\alpha$, precisely the original strict event.
\end{proof}

\section{Two reflected pairs and a one-third tail}

\begin{lemma}[Reflected binomial masses]\label{lem:reflection}
Let $X\sim\Bin(n,u)$, $0<u<1/2$, and $f_j=\Pp[X=j]$.
If $0\le i<j\le n$ and
$c=(i+j+1)/2\le u(n+1)$, then $f_j\ge f_i$.
\end{lemma}
\begin{proof}
The ratio is the product of $u(n+1-\ell)/((1-u)\ell)$
for $\ell=i+1,\ldots,j$. Pair indices $\ell=c-z,c+z$.
After clearing positive denominators, each paired product minus
one has numerator
\[
 u^2(n+1-c)^2-(1-u)^2c^2+
       ((1-u)^2-u^2)z^2\ge0.
\]
The centre hypothesis gives the first inequality and $u<1/2$
gives the sign of the last coefficient. An unpaired central factor
is also at least one. Multiplication proves the claim.
\end{proof}

\begin{proposition}[Four-tail aggregation]\label{prop:four}
Let $n\ge5$, $r$ be an integer, $4/3\le d\le r\le n$ and
$t=r/(n+3d)<1/3$. With $X\sim\Bin(n,t)$, put
$r_i=\lfloor r-id\rfloor$ and $T_i=\Pp[X>r_i]$.
Then
\begin{equation}\label{eq:pairs}
 T_0\ge1-T_3,\qquad T_1\ge1-T_2.
\end{equation}
Consequently the probability $H$ in~\eqref{eq:H} satisfies
\begin{equation}\label{eq:aggregate}
 H-t\ge(q^3-t^3)T_0+tq(q-t)(3T_1-1),\qquad q=1-t.
\end{equation}
\end{proposition}
\begin{proof}
Pair a lower-tail index $i=r_3-v$ with $j=r+1+v$ for the
first comparison, and $i=r_2-v$ with $j=r_1+1+v$ for the second.
Here $v$ runs from zero through every lower-tail index. A negative
lower cutoff makes the corresponding lower tail empty.
Otherwise $i<j$ and, in either pairing,
\[
 i+j\le2r-3d+1<n,
 \qquad c\le r-\tfrac32d+1.
\]
Indeed $n>3r-3d$ by the bias assumption, and
$n-(2r-3d+1)>r-1\ge0$. This same upper sum bounds the largest
paired upper index, so all indices are in support. Moreover, $t(n+3d)=r$ gives
\begin{align*}
 t(n+1)&=r-3dt+t,\\
 t(n+1)-c&\ge d(\tfrac32-3t)-q
       \ge1-3t>0,
\end{align*}
where the second inequality uses $d\ge4/3$.
Lemma~\ref{lem:reflection} proves~\eqref{eq:pairs} by summation.
Substituting $T_3\ge1-T_0$ and $T_2\ge1-T_1$ into~\eqref{eq:H}
gives~\eqref{eq:aggregate}; its constant term is
$3t^2q+t^3-t=-tq(q-t)$.
\end{proof}

All coefficients on the right of~\eqref{eq:aggregate} are
nonnegative. Thus the remaining crux is a one-third estimate,
not the false half-tail premise.

\begin{lemma}[The middle tail]\label{lem:middle}
Let $n\ge5$, let $r$ be an integer and let $1<d\le r\le n$.
If $t=r/(n+3d)<1/3$, then
\[
 \Pp[\Bin(n,t)>\lfloor r-d\rfloor]\ge\tfrac13.
\]
\end{lemma}
\begin{proof}
Set $h=\lceil d\rceil\ge2$ and $k=\lfloor r-d\rfloor=r-h\ge0$.
Since $n>3(r-d)\ge3k$, we have
\begin{equation}\label{eq:ceiling}
 t=\frac{k+h}{n+3d}\ge\frac{k+h}{n+3h}
       \ge\frac{k+2}{n+6}=:t_0<\frac13.
\end{equation}
The second comparison follows because $(k+h)/(n+3h)$ increases
with $h$ when $n>3k$. Coupling binomial bits therefore bounds
the required tail below by $\Pp[\Bin(n,t_0)>k]$.

For $k\ge9$ we use the actual bias $t$. Its mean satisfies
$nt=(r-d)+d(1-3t)>r-d\ge k$. Put $\ell=\lfloor nt\rfloor\ge9$.
Doerr~\cite[Lemma~8, v4]{doerr} states that for $1/n\le u<1$
and $1\le\lfloor nu\rfloor<n$,
\[
 \Pp[\Bin(n,u)>nu]>
 \frac12-\sqrt{\frac{n}{2\pi\lfloor nu\rfloor(n-\lfloor nu\rfloor)}}.
\]
Here $t\ge1/n$ and $n-\ell>2n/3$, so
\[
 \Pp[X>nt]>\frac12-\sqrt{\frac3{4\pi\ell}}
 \ge\frac12-\sqrt{\frac1{12\pi}}>\frac13,
\]
using $\pi>3$. Since $k<nt$, this proves the required tail bound.

For $0\le k\le8$ and $n>5k+4$, choose the smallest integer $m$
whose cumulative probability under $\Bin(n,t_0)$ is at least $1/2$.
This is an integer weak median: the probability below $m$ is less than
$1/2$, so the probability at least $m$ is greater than $1/2$.
The estimate of Kaas and Buhrman~\cite[Theorem~3]{kaas}, which holds
for every weak median, gives
$|nt_0-m|\le\max(t_0,1-t_0)$. Hence
\[
 m\ge nt_0-(1-t_0)=t_0(n+1)-1>k,
\]
where the last inequality is exactly $n>5k+4$.
Thus $\Pp[\Bin(n,t_0)>k]\ge1/2$.

The remaining possibilities are exactly
\begin{equation}\label{eq:finite}
 \mathcal F=\{(n,k):0\le k\le8,
                  \ \max(5,3k+1)\le n\le5k+4\}.
\end{equation}
For these 103 pairs, the exact integer inequalities are
\begin{equation}\label{eq:integer}
 3\sum_{j=k+1}^{n}\binom nj(k+2)^j(n-k+4)^{n-j}
       >(n+6)^n.
\end{equation}
The complete range and checking method are in
Appendix~\ref{app:finite}; all inequalities hold. This completes
the finite-to-universal reduction.
\end{proof}

Proposition~\ref{prop:four} and Lemma~\ref{lem:middle} prove
\eqref{eq:endpoint} for every $d\ge4/3$ in the capacity domain,
including arbitrarily large ratios.

\section{Small ratios and completion}

For the remaining positive ratios, the reduced denominator bound
in Lemma~\ref{lem:capacity} leaves exactly
$d=1/3,1/2,2/3,1$. The case $d=1$ is equal weights.
Write $f_j=\Pp[X=j]$, $Q_j=\Pp[X>r-j]$, with zero masses
outside $0,\ldots,n$.

For $d=1/3$, conditioning gives $H=Q_0+(1-q^3)f_r$.
Compare with $E=Q_0+tf_r=\Pp[\Bin(n+1,t)>r]$ at
$t=r/(n+1)$. Then $H-E=tq(2-t)f_r\ge0$, and
$E\ge t$ by~\eqref{eq:equal}.

For $d=2/3$, the four conditional tails are $Q_0,Q_1,Q_2,Q_2$.
Compare with
$E=q^2Q_0+2tqQ_1+t^2Q_2=\Pp[\Bin(n+2,t)>r]$ at
$t=r/(n+2)$. Subtraction gives
\[
 H-E=tq\{q(Q_1-Q_0)+2t(Q_2-Q_1)\}\ge0.
\]
Again~\eqref{eq:equal} applies, since the equal-binomial size
is larger than $3r$ in each comparison.

For $d=1/2$, $H=q^3Q_0+3tqQ_1+t^3Q_2$.
Merge two half-units into one unit, giving the one-exceptional
probability $M=q^2Q_0+2tqQ_1+t^2Q_2$. Its total unnormalized
weight is still $n+3/2$, so~\cite[Theorem~1]{one} and
Lemma~\ref{lem:bridge} give $M\ge t$ at $t=r/(n+3/2)$.
The adjacent-mass identity yields
\[
 H-M=tq(qf_r-tf_{r-1})
    =t^2q f_{r-1}\frac{n-2r+1}{r}\ge0.
\]
Here $r\ge1$ and $t<1/3$ imply the integer inequality
$n\ge3r-1$, so $r-1\le n$ and $n-2r+1\ge r>0$.
Thus the ratio calculation has valid support. These comparisons
settle all small capacity ratios, without asserting a general
splitting or merging order.

\begin{proof}[Completion of Theorem~\ref{thm:main}]
For $n\ge5$, $a,b>0$ and $0<\alpha<1/3$, settle singleton
success first, then apply Lemma~\ref{lem:capacity}. The large-ratio
and small-ratio arguments above give~\eqref{eq:endpoint};
the zero ratio uses~\eqref{eq:equal}. Containment and propagation
in that lemma return to the original bias and strict event.

For $n\le4$ there are at most seven positive weights. The
support-seven candidate~\cite{seven} and Lemma~\ref{lem:bridge}
give the strict interior. If $a=0$ or $b=0$, the positive weights
are equal; the one-exceptional input and the same bridge apply.
At $p=0$ the non-strict conclusion is immediate.

At $p=1/3$, fix the weights and let $\mathcal U$ be the subsets
of weight at least $1/3$. For $x<1/3$ sufficiently close to $1/3$,
strict exceedance of $x$ is exactly $\mathcal U$. Its probability
is a polynomial in $x$ and is at least $x$ by the interior result.
Letting $x\uparrow1/3$ gives
$\Pp_{1/3}(\mathcal U)\ge1/3$, the claimed non-strict endpoint.
\end{proof}

The endpoint convention cannot be strengthened for the whole class.
Three weights $1/3$ (take $b=0$) have strict probability
$7/27<1/3$ at bias $1/3$. For $1/3<p<1/2$, their non-strict
probability is $3p^2-2p^3<p$. Thus the class-wide initial bias
interval cannot extend beyond $1/3$. These are inherited
equal-weight obstructions~\cite[Proposition~7]{ms}.

\section{Scope, further extensions, and assurance}

\paragraph{Scope and further directions.}
Theorem~\ref{thm:main} covers every real nonnegative pair $a,b$
and finite $n\ge1$ in its normalization. Corollary~\ref{cor:union}
also uses the earlier one- and two-exceptional candidates.
Two positive classes both of multiplicity at least four and unequal
exceptional coordinates remain separate directions. No general
two-valued theorem or uniform surplus is claimed. Even strict-event
probability can equal $p$: with $n=1$, $a=1/100$, $b=97/100$
and $p=1/5$, strict success occurs exactly when the ordinary bit
succeeds. The infinite-range conclusion depends on the written
reductions, not on a bounded sweep.

\paragraph{Research standard, status and verification.}
The author uses his own published \emph{AI Assisted Mathematical
Research Public Release Standard} (AIM-R), v2.6 Accepted~\cite{aimr},
as a research and verification protocol; it is not external
accreditation. The main theorem, union corollary and new analytic
components retain candidate status; the 103 inequalities are exact
finite arithmetic results. The conventional argument is given here.
Participating examination included a statement-first attack followed
by proof-aware examination of the complete analytic composition.
Separate exact implementations reproduced all finite premises.
The work is not formalized; inherited candidate dependencies and
remaining human/mechanical coverage are mapped in the accompanying
Public Research Assurance Record.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex assisted with proof development, programming, literature
assessment, examination and exposition; the inherited one-pivot
work includes Claude (Anthropic) assistance. Claude provided adversarial
AI review of R1; the support records its scope and the affected R2 checks.
The report distinguishes participating checks and the fresh-context
exposition assessment. Robert Barritz directed scope and verification and
retains publication and correction responsibility. No qualified
human mathematical examination is recorded; AI examination supplies
no human reading.

\paragraph{Tools and computational resources.}
The decisive checks use JavaScript BigInt integer arithmetic in
Node.js. They require no solver, accelerator, network or external
AI service. LaTeX produces the article; Python supports packaging
and artifact inspection. The report gives exact software identities,
scoped reproduction costs, controls and remaining shared trust bases.

\paragraph{Reproducibility and supporting material.}
The accompanying support archive is\par\noindent\file{three_exceptional_support_r2.zip},
Version~1 (preparation R2). It contains this exact PDF and its LaTeX
source, \file{README.md}, \file{VERIFY.md}, and the
\emph{Verification and Reproducibility Report}, R2,
\file{VERIFICATION_REPORT.md}.
The matching Public Research Assurance Record is\par\noindent
\file{assurance/PUBLIC_RESEARCH_ASSURANCE_RECORD.json}.
The guide separates inspection, identity checks, the decisive finite
premises, the retained separate implementation and semantic controls.
The proof and these artifacts can be examined without the original
AI conversations.

\paragraph{Reuse and declarations.}
Original material is offered under CC0~1.0 Universal. Cited
third-party work retains its own rights; the support rights map
excludes redistribution of third-party source PDFs.

\paragraph{Corrections.}
Use \href{https://tally.so/r/XxVr7O}{\texttt{https://tally.so/r/XxVr7O}},
identifying the edition and affected statement. Released editions
will be preserved and substantive corrections linked to affected
versions. The supporting Control Sheet records responsibility and
the protocol's response process.

\appendix
\section{The complete finite residue}\label{app:finite}

For $k=0$ the range~\eqref{eq:finite} is empty. The other rows
below are exhaustive; thus there are
$5+8+10+12+14+16+18+20=103$ pairs.
\begin{center}
\begin{tabular}{@{}rrr@{}}\toprule
$k$ & inclusive range of $n$ & count\\\midrule
1 & 5--9 & 5\\
2 & 7--14 & 8\\
3 & 10--19 & 10\\
4 & 13--24 & 12\\
5 & 16--29 & 14\\
6 & 19--34 & 16\\
7 & 22--39 & 18\\
8 & 25--44 & 20\\\bottomrule
\end{tabular}
\end{center}
For each pair put $A=k+2$, $D=n+6$ and compute
$Z=\sum_{j=k+1}^n\binom nj A^j(D-A)^{n-j}$.
The premise is exactly $3Z>D^n$; no rounding or sampling is used.
A second computation expands $((D-A)+Az)^n$, checks that all
coefficients sum to $D^n$, and sums those above degree $k$.
A separately written retained checker computes the binomial sum.
All 103 comparisons pass; the smallest tail is
\[
 \Pp[\Bin(7,4/13)>2]=\frac{23244736}{62748517},
 \qquad 3\Pp[\Bin(7,4/13)>2]-1
      =\frac{6985691}{62748517}>0.
\]
The support supplies every integer numerator and denominator,
the short implementations and meaningful negative controls.
Those checks establish this finite residue. The universal conclusion
also needs Lemma~\ref{lem:middle} and the other analytic bridges.

\end{document}